\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,array}
\usepackage{placeins}
\usepackage[letterpaper,margin=1.12in,headheight=14pt,heightrounded]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The homogeneous SHGH conjecture for n ≥ 36 via clusters of four and monomial valuations},
  pdfauthor={Han Zhou},
  pdfsubject={Interpolation at very general points of the complex projective plane},
  pdfkeywords={SHGH conjecture, fat points, monomial valuations, Nagata conjecture, Lean 4},
  pdflang={en}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\len}{\lambda}
\title[The homogeneous SHGH conjecture for $n\ge36$]{The homogeneous SHGH conjecture for $n\ge36$\\via clusters of four and monomial valuations}
\author{Han Zhou}
\address{Independent researcher}
\email{hanzhou092@gmail.com}
\date{15 December 2026}
\thanks{Lean~4 formalization (tag \href{https://github.com/hanz-g/Homogeneous-SHGH36/tree/v1.1.0}{\texttt{v1.1.0}}) at \url{https://github.com/hanz-g/Homogeneous-SHGH36}.}
\begin{document}
\begin{abstract}
We prove the homogeneous Segre--Harbourne--Gimigliano--Hirschowitz
(SHGH) conjecture for every $n\ge36$. At $n$ very general points of
$\PP^2_\CC$, vanishing to a common order $m$ imposes the expected
number of conditions on forms of degree $d$, simultaneously for all
integers $d,m\ge0$.

Write $n=4b+e$ with $e\in\{0,2,3,5\}$. We extend the four-point
degeneration of \'Evain and Buckley--Zompatori by retaining $e$
fixed residual points. This gives a sufficient criterion for
non-speciality in terms of two jet maps with multiplicities
$((2m+1)^b,m^e)$ and $((2m)^b,m^e)$. For $n>36$ we prove that the class
$\sqrt n\,H-2\sum_{i=1}^b E_i-\sum_{j=b+1}^{b+e}E_j$
on the blow-up at $b+e$ very general points is strictly nef.
The proof uses a weighted collision in a truncated monomial
valuation chart supplied by Tevelev's valuative Nagata theorem.
For $n=36$ the corresponding class is nef by the nine-point cubic.
We combine these bounds with Kodaira vanishing and, for the five
counts $37,41,45,49,53$, Xu's moving-point inequality.
Results of Dumnicki and Ro\'e cover $m\le42$ and $n\ge4m^2$,
respectively. We also describe an independent algebraic proof of
the main theorem formalized in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}

Let $p_1,\ldots,p_n\in\PP^2_\CC$ be $n$ very general points of the
complex projective plane. Let $\mathcal I_{n,m}$ be the ideal sheaf of the homogeneous
fat-point scheme of multiplicity $m\ge0$ supported at
$p_1,\ldots,p_n$, and set
\[
 \mathcal I_{n,m}=\bigcap_{i=1}^n\mathcal I_{p_i}^{m},
 \qquad \len(m)=\binom{m+1}{2},
 \qquad N_d=\binom{d+2}{2}.
\]
Vanishing to order at least $m$ at a single point is expressed by
$\len(m)$ linear equations on the $N_d$-dimensional space
$H^0(\PP^2,\mathcal O(d))$ of homogeneous forms of degree $d$.
Thus the expected dimension of
$H^0(\PP^2,\mathcal I_{n,m}(d))$ is $\max\{0,N_d-n\len(m)\}$.
When equality holds, the linear system is called \emph{non-special}.
Equivalently, on an affine chart containing $p_1,\ldots,p_n$, let
$S_d\subset\CC[x,y]$ be the space of polynomials of total degree at
most $d$ and let $\operatorname{ev}_d\colon S_d\to\CC^{n\len(m)}$
be the simultaneous order-$m$ Taylor jet evaluation map at
$p_1,\ldots,p_n$. Non-speciality means that $\operatorname{ev}_d$
has maximal rank $\min\{N_d,n\len(m)\}$.

Determining which linear systems of plane curves with general
multiple points are special is the content of the
Segre--Harbourne--Gimigliano--Hirschowitz (SHGH) conjecture
\cite{Seg,Har,Gim,Hir}. On the blow-up $X_n$ of $\PP^2$ at
$p_1,\ldots,p_n$ with hyperplane pullback $H$ and exceptional
divisors $E_1,\ldots,E_n$, the conjecture predicts that every
special effective divisor class
\[
 D=dH-\sum_{i=1}^n m_iE_i
\]
is forced by $(-1)$-curves $C\subset X_n$ meeting $D$ with
$D\cdot C\le-2$ (so that $C$ splits off with multiplicity at least
two in the fixed locus). For $n\le9$ the conjecture is classical
\cite{Nag,Har}. Examples of special homogeneous systems include
double lines through two points and double conics through five
points. For nine very general points all homogeneous systems are
non-special.

For $n\ge10$, the problem is closely tied to Nagata's conjecture
\cite{Nag}, which asserts that any plane curve of degree $d>0$
with multiplicities $m_i$ at $n$ very general points satisfies
\[
 \sum_{i=1}^n m_i<d\sqrt n.
\]
Nagata proved this inequality when
$n$ is a square $k^2\ge16$ in his counterexample to Hilbert's
fourteenth problem. Proofs for all $n\ge10$ are given in
\cite{OAI,Tev}. For $n\ge10$ this bound precludes negative
intersection between an effective homogeneous class
$D=dH-m\sum E_i$ and a $(-1)$-curve. Indeed, for $m>0$ we have
$d>m\sqrt n$, while a plane $(-1)$-curve of degree $\delta>0$
satisfies $\sum a_i<\delta\sqrt n$. Thus the homogeneous SHGH
prediction takes the form \eqref{target}.

For fixed $n\ge10$, \eqref{target} for all $d,m$ implies Nagata's
inequality. A violation would give, by cyclic symmetrization as in
Proposition~\ref{weighted}, a nonzero form of degree $d\le m\sqrt n$
with common order at least $m>0$. But $3d<nm$, so
$N_{rd}<n\len(rm)$ for $r\gg0$, contradicting \eqref{target} for
its $r$-th power. Nagata's bound leaves a gap of width about
$(\sqrt n-3)/2$ up to the threshold
$v\approx(m+1/2)\sqrt n-3/2$.

For $n\ge10$, Alexander and Hirschowitz \cite{AH} cover $m=2$,
Ciliberto--Miranda \cite{CM98,CM00} treat $m\le12$,
and Dumnicki \cite[Theorem~32]{Dum} proves the SHGH criterion
for $m\le42$. Ro\'e \cite{Roe} proves \eqref{target} for
$n\ge4m^2$ by \'Evain's differential Horace method \cite{Eva07}.
\'Evain treated powers of four \cite{Eva} and then all squares
$n=k^2$ with $k\ge4$ \cite{Eva07} (see also \cite{Eva05,Roe}).
Buckley--Zompatori \cite[Theorem~1]{BZ} give a product reduction
under hypotheses on both factors. We extend four-point gluing to
fixed residual points and prove weighted nef bounds to treat all
$n\ge36$, including every nonsquare in this range.

\begin{theorem}\label{main}
For each integer $n\ge36$ there is a countable union of proper
Zariski-closed subsets of $(\PP^2_\CC)^n$, with nonempty complement,
such that every tuple in the complement consists of distinct points
and satisfies, simultaneously for all integers $d,m\ge0$,
\begin{equation}\label{target}
 h^0(\PP^2,\mathcal I_{n,m}(d))=\max\{0,N_d-n\len(m)\}.
\end{equation}
\end{theorem}

For fixed $n$ and $m>0$, let $d_-\ge0$ be the unique integer such
that
\begin{equation}\label{critdef}
 N_{d_-}\le n\len(m)<N_{d_-+1},
 \qquad d_+=d_-+1
\end{equation}
(equivalently $d_-=\lfloor v\rfloor$, where
$v=\sqrt{nm(m+1)+1/4}-3/2$ solves $N_v=n\len(m)$). The ideal-sheaf exact sequence
\[
 0\longrightarrow\mathcal I_{n,m}(d)
  \longrightarrow\mathcal O_{\PP^2}(d)
  \longrightarrow(\mathcal O_{\PP^2}/\mathcal I_{n,m})(d)
  \longrightarrow 0
\]
for the length-$n\len(m)$ fat-point scheme yields
\[
 h^0(\PP^2,\mathcal I_{n,m}(d))-h^1(\PP^2,\mathcal I_{n,m}(d))
 =N_d-n\len(m),
\]
so \eqref{target} holds in degree $d$ if and only if
$h^0(\PP^2,\mathcal I_{n,m}(d))=0$ for $d\le d_-$ and
$h^1(\PP^2,\mathcal I_{n,m}(d))=0$ for $d\ge d_+$ (at $d_-$, the vanishings of $h^0$ and $h^1$ are equivalent
whenever $N_{d_-}=n\len(m)$).

For a line $L\subset\PP^2$ avoiding
$p_1,\ldots,p_n$, the exact sequence
\[
 0\longrightarrow\mathcal I_{n,m}(d-1)
  \longrightarrow\mathcal I_{n,m}(d)
  \longrightarrow\mathcal O_L(d)\longrightarrow 0
\]
together with $H^1(L,\mathcal O_L(d))=0$ (for all $d\ge0$) shows
that $h^0(\PP^2,\mathcal I_{n,m}(d))$ is nondecreasing in $d$ while
$h^1(\PP^2,\mathcal I_{n,m}(d))$ is nonincreasing in $d$.
Equivalently, in $\PP^2\setminus L\cong\CC^2$, we have
$\ker\operatorname{ev}_d=H^0(\PP^2,\mathcal I_{n,m}(d))$ and
$\operatorname{coker}\operatorname{ev}_d\cong H^1(\PP^2,\mathcal I_{n,m}(d))$.
Since $\operatorname{ev}_d$ is the restriction of
$\operatorname{ev}_{d'}$ for $d\le d'$, injectivity at $d_-$
gives injectivity for all $d\le d_-$, and surjectivity at $d_+$
gives surjectivity for all $d\ge d_+$. These two tests suffice
to prove \eqref{target}.

Geometrically, our proof combines a four-point cluster
degeneration with weighted nefness on a blow-up of fewer points.
Writing $n=4b+e$ with $e\in\{0,2,3,5\}$, we degenerate $\PP^2$
into the union of $X_b=\operatorname{Bl}_{P_1,\ldots,P_b}\PP^2$
(retaining $e$ fixed residual points of multiplicity $m$) and $b$
exceptional planes $\PP^2_i$ (each carrying four points of
multiplicity $m$), extending the $e=0$ degeneration of \'Evain
\cite{Eva} and Buckley--Zompatori \cite[Theorem~2]{BZ} in the
Ciliberto--Miranda framework \cite{CM98}. Twisting by
$-2m\sum_{i=1}^b\PP^2_i$ leads to matching conditions on the
lines $E_i\cong\PP^1$. Transversality of the degree-$2m$ traces
gives a sufficient criterion at either critical degree. On
$X_q$, where $q=b+e$, it suffices to prove $H^0$-vanishing for
the upper system $((2m+1)^b,m^e)$ and $H^1$-vanishing for the
lower system $((2m)^b,m^e)$.

For $m>\sqrt n/2$ the upper divisor $D'$ meets the nef class
$F(2^b,1^e)=\sqrt n\,H-2\sum_{i=1}^b E_i-\sum_{j=b+1}^{q}E_j$
negatively. For the lower divisor $D$ we write
\[
 D-K_{X_q}=mF(2^b,1^e)+F(1^q)+\varepsilon H,\qquad
 \varepsilon=d+3-m\sqrt n-\sqrt q.
\]
This decomposition gives ampleness if $\varepsilon>0$, and
also if $\varepsilon=0$ and $e>0$. Kodaira vanishing then applies.
The test always works at $d_+$ in this range. At $d_-$ and
$m\ge43$, five point counts require a further argument using
Xu's inequality \cite{Xu} and $300$ exact integer checks.

To align our approach with the Lean proof (\S\ref{leansec}), we
use a single filtered rank estimate (Lemma~\ref{collision}) for the
weighted collision (\S\ref{weightedsec}) and the four-point transfer
(\S\ref{gluing}). We truncate Tevelev's valuation chart
\cite[Theorem~C]{Tev} for $n/4>9$ and use the nine-point cubic at
$n=36$. Sections~\ref{outerproof} and~\ref{sharp} complete the
geometric proof using Dumnicki \cite{Dum} and Ro\'e \cite{Roe}.

\begin{remark}[Very general tuples]\label{rem:verygeneral}
We take points in a fixed affine chart whose coordinates are
algebraically independent over $\QQ$. The excluded tuples lie
on the hyperplanes at infinity or the zero loci of the countably
many nonzero rational polynomials in the coordinates, homogenized
separately in each block. The complement is nonempty since $\CC$
has infinite transcendence degree over $\QQ$. In particular, every
jet matrix used to test interpolation at the marked points has
entries polynomial in those coordinates over $\QQ$. Any minor
nonzero at some complex tuple is therefore nonzero at every such
independent tuple. This gives simultaneous generic rank for all
degrees and multiplicities.
\end{remark}

\section{Filtered collision and weighted nef classes}\label{weightedsec}
\enlargethispage*{2\baselineskip}

Ciliberto--Miranda \cite[\S2]{CM98} blow up a line in the central
plane and twist by a component of the special fiber.
Buckley--Zompatori \cite{BZ} blow up points, with the twist prescribing
multiplicity $k$ at each centre and degree $k$ on its exceptional plane.
For $n>36$, Proposition~\ref{weighted} uses a weighted analogue.
In the $(4,n,1)$-weighted blow-up, matching along $\PP(4,n)$ links
the weighted order at the centre to the weighted degree on $\PP(1,4,n)$.
Tevelev's theorem \cite[Theorem~C]{Tev} bounds this weight from above
and our configuration of points bounds it from below.

Lemma~\ref{collision} imposes $E_k(f)\in T_{k-1}$ on the same $f$
for all $k$. In Proposition~\ref{weighted} this bounds every weight
in the pullback from below. In Proposition~\ref{transfer} it forces
vanishing below degree $2m$ while retaining the trace conditions
in degree $2m$.

\begin{lemma}\label{collision}
Let $V,T,Y$ be finite-dimensional vector spaces over $\CC$, and let
$F\colon V\to Y$ and $E_0,\ldots,E_D\colon V\to T$ be linear maps.
Let $E(z)=\sum_{j=0}^D z^j E_j\colon V\to T$ be the family of linear
maps parametrized by $z\in\CC$. Suppose
$0=T_{-1}\subseteq T_0\subseteq\cdots\subseteq T_D\subseteq T$ is
an increasing filtration such that $\operatorname{im}(E_j)\subseteq T_j$
for every $0\le j\le D$. Then for all but finitely many $z\in\CC$, the
linear map $(F,E(z))\colon V\to Y\oplus T$ satisfies
\begin{equation}\label{filteredbound}
 \dim\ker\bigl(F,E(z)\bigr)\ \le\
 \dim\bigl\{f\in\ker F : E_k(f)\in T_{k-1}
 \text{ for all }0\le k\le D\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
For each $0\le k\le D$, let $\pi_k\colon T\to T/T_{k-1}$ be the
quotient projection. Since $\operatorname{im}(E_j)\subseteq T_j\subseteq T_{k-1}$
for all $j<k$, we have $\pi_k E(z)=z^k G_k(z)$ where
$G_k(z)=\sum_{j=k}^D z^{j-k}\pi_k E_j$ is polynomial in $z$.
For every $z\ne0$, the map $G(z)=(F,G_0(z),\ldots,G_D(z))$
satisfies $\ker(F,E(z))\subseteq\ker G(z)$, hence
$\operatorname{rank}(F,E(z))\ge\operatorname{rank}G(z)$.
At $z=0$, we have $G_k(0)=\pi_k E_k$, so $\ker G(0)$ is precisely
the right-hand space in \eqref{filteredbound}. If
$\operatorname{rank}G(0)=0$ then \eqref{filteredbound} is immediate.
Otherwise a maximal nonvanishing minor of $G(0)$ in fixed
bases gives a nonzero polynomial in $z$, which stays nonzero for
all $z\ne0$ outside its finite zero set. Thus
$\operatorname{rank}G(z)\ge\operatorname{rank}G(0)$ for all but
finitely many $z\in\CC$, and rank--nullity yields
\eqref{filteredbound}.
\end{proof}

On a blow-up of plane points let $H$ be the pullback of a line
and let $E_i$ denote total exceptional classes. For a weight
vector $y$ write
\[
 F(y)=\|y\|_2 H-\sum_i y_iE_i.
\]
Exponents in a list of weights denote repetitions.

\begin{proposition}\label{weighted}
Let $b\ge0$ and let $e=0$ or $e\ge2$ be integers with
$n=4b+e>36$. Then $F(2^b,1^e)$ is strictly nef on the blow-up of
$b+e$ very general points, meaning that it has positive intersection
with every integral curve. For $n=36$ and $e=0$ (so $b=9$) the class
$F(2^9)$ is nef.
\end{proposition}
\begin{proof}
For $n=36$ and $e=0$, the class $-K_{X_9}=3H-\sum_{i=1}^9 E_i$ is
represented by the strict transform of the smooth plane cubic
through $9$ very general points and has $(-K_{X_9})^2=0$, so
$-K_{X_9}$ and hence $F(2^9)=-2K_{X_9}$ are nef on $X_9$.

Assume now $n=4b+e>36$. Every exceptional curve $E_i$ has positive
intersection ($2$ or $1$) with $F(2^b,1^e)$. Let $C$ be the strict
transform of an integral plane curve of degree $d>0$ with orders
$a_1,\ldots,a_b$ at the first $b$ points and $c_1,\ldots,c_e$ at
the last $e$ points, and put $A=\sum_{i=1}^b a_i$. We must prove
\begin{equation}\label{weightedineq}
 2A+\sum_{j=1}^e c_j < d\sqrt n.
\end{equation}
On the affine tuple space $(\CC^2)^{b+e}$, define the labeled
Taylor evaluation matrix $\mathcal M(P)$ evaluating the order-$a_i$
and order-$c_j$ jets of $S_d$ independently at each coordinate of
$P$ into its own target summand (even when coordinates coincide).
Its entries are polynomials over $\QQ$ in the coordinates of $P$,
so the locus $\{\ker\mathcal M(P)\ne0\}\subset(\CC^2)^{b+e}$ is cut
out by its $N_d\times N_d$ minors and is Zariski-closed over $\QQ$.
By Remark~\ref{rem:verygeneral}, nonemptiness at our very general
tuple forces $\ker\mathcal M(P)\ne0$ for every
$P\in(\CC^2)^{b+e}$. In particular, if $e\ge2$ then
(by permuting the last $e$ points) all $e$ cyclic shifts of
$(c_1,\ldots,c_e)$ admit nonzero forms in $S_d$ at the same very
general $(b+e)$-tuple. Multiplying
one nonzero form from each of the $e$ shifts produces a nonzero
polynomial in $S_{ed}$ with orders at least $ea_i$ at the first
$b$ points and at least $\mu=\sum_{j=1}^e c_j$ at each of the last
$e$ points. Replacing $(d,a_i)$ by $(ed,ea_i)$ and dividing by $e$
at the end, it suffices to prove that whenever $d>0$ and a nonzero
polynomial in $S_d$ has orders at least $a_1,\ldots,a_b$ at the
first $b$ points and common order $\mu$ at the last $e$ points
(taking $\mu=0$ when $e=0$), one has $2A+e\mu<d\sqrt n$.

\emph{Step 1 (Truncated $(4,n)$-valuation chart).} Set
$g=\gcd(4,n)$, $p=4/g$, and $q=n/g$, so $\gcd(p,q)=1$ and
$q/p=n/4>9$. In the affine chart $\CC^2\subset\PP^2$ with standard
coordinates $(x,y)$, applying \cite[Theorem~C]{Tev} to $(p,q)$ and
multiplying by $g$ yields regular local parameters $(u,v)$ at
$0\in\CC^2$ such that the monomial valuation
\[
 \nu_{4,n}\!\Bigl(\sum c_{\alpha\beta}u^\alpha v^\beta\Bigr)
 =\min_{c_{\alpha\beta}\ne0}(4\alpha+n\beta)
 =g\,\nu_{p,q}\!\Bigl(\sum c_{\alpha\beta}u^\alpha v^\beta\Bigr)
\]
satisfies $\nu_{4,n}(f)<gd\sqrt{pq}=2d\sqrt n$ for every nonzero
$f\in S_d$.
In the completed local ring write $(x,y)=\psi(u,v)$ for the
inverse formal coordinate change fixing the origin. Choose an
integer $N>d\sqrt n/2$ and let $\Phi\colon\CC^2\to\CC^2$ be the polynomial map obtained by
truncating $\psi(u,v)$ modulo $(u,v)^N$. For every nonzero
$f\in S_d$, we have $f\circ\Phi\equiv f\circ\psi\pmod{(u,v)^N}$.
Since $n>4$, every monomial $u^\alpha v^\beta\in(u,v)^N$ has
$(4,n)$-weight $4\alpha+n\beta\ge4(\alpha+\beta)\ge4N>2d\sqrt n$,
so the terms of weight below $2d\sqrt n$ coincide in
$f\circ\Phi$ and $f\circ\psi$. Consequently, for every nonzero
$f\in S_d$, the polynomial $f\circ\Phi\in\CC[u,v]$ contains a
nonzero monomial $u^\alpha v^\beta$ with
\begin{equation}\label{valuation}
 4\alpha+n\beta < 2d\sqrt n.
\end{equation}

\emph{Step 2 (Weighted-degree lower bound on $\PP(1,4,n)$).} For
any $s\ge0$ and nonzero
$g=\sum c_{\alpha\beta}u^\alpha v^\beta\in\CC[u,v]$, define the
\emph{maximum} $(4,s)$-weight
\[
 D_s(g)=\max_{c_{\alpha\beta}\ne0}(4\alpha+s\beta),
\]
which is additive on nonzero products and satisfies
$D_s(g_1+g_2)\le\max\{D_s(g_1),D_s(g_2)\}$ whenever $g_1+g_2\ne0$.
In the affine chart of $\PP(1,4,n)$ put $b$ points on $v=0$.
Choose the remaining $e$ points as images of points on the
parabola $u=w^2$ under $(u,w)\mapsto(u,R(u)w)$. Explicitly, put
\begin{gather*}
 r_i=e^2+i\ (1\le i\le b),\qquad t_j=j\ (1\le j\le e),\qquad
 R(u)=\prod_{i=1}^{b}(u-r_i), \\
 Q_i=(r_i,0)\ (1\le i\le b),\qquad
 Q'_j=\bigl(t_j^2,\,R(t_j^2)t_j\bigr)\ (1\le j\le e).
\end{gather*}
These $b+e$ points are pairwise distinct and satisfy
$R(t_j^2)\ne0$ for every $j$ (as $t_j^2\le e^2<r_i$).
We claim that every nonzero $g\in\CC[u,v]$ vanishing to order at
least $a_i$ at $Q_i$ and $\mu$ at $Q'_j$ satisfies
\begin{equation}\label{maxwt}
 D_n(g)\ge 4A+2e\mu.
\end{equation}

To prove \eqref{maxwt}, substitute $v=R(u)w$ to obtain a nonzero
pullback $\tilde g(u,w)=g(u,R(u)w)$. Because $D_e(u)=4$ and
$D_e(R(u)w)=4b+e=n$, we have $D_e(\tilde g)\le D_n(g)$. Since $g$
vanishes to order at least $a_i$ at $(r_i,0)$ and $(u-r_i)\mid R(u)$,
each $(u-r_i)^{a_i}$ divides $\tilde g$, so
\[
 \tilde g(u,w)=\Bigl(\prod_{i=1}^{b}(u-r_i)^{a_i}\Bigr)h(u,w)
\]
for a nonzero $h\in\CC[u,w]$, and additivity of $D_e$ yields
$D_n(g)\ge D_e(\tilde g)=4A+D_e(h)$. This already gives
\eqref{maxwt} when $e=0$. For $e\ge2$, the map
$(u,w)\mapsto(u,R(u)w)$ sends $(t_j^2,t_j)$ to $Q'_j$ and
$R(t_j^2)\ne0$, so $h$ vanishes to order at least $\mu$ at each
$(t_j^2,t_j)$. Factor $h(u,w)=(u-w^2)^r h_0(u,w)$ with $r\ge0$
maximal, so $h_0(w^2,w)\not\equiv0$. Since
$D_e(u-w^2)=\max\{4,2e\}=2e$, we have $D_e(h)=2er+D_e(h_0)$, which
already gives $D_e(h)\ge 2e\mu$ if $r\ge\mu$. If $r<\mu$, smoothness
of $u-w^2$ at each $(t_j^2,t_j)$ implies that $h_0$ vanishes to
order at least $\mu-r$ there, so
$\prod_{j=1}^{e}(w-t_j)^{\mu-r}$ divides $h_0(w^2,w)$ and hence
$\deg h_0(w^2,w)\ge e(\mu-r)$. Because $e\ge2$ gives
$2(2\alpha+\beta)\le4\alpha+e\beta$ on every monomial
$u^\alpha w^\beta$, we obtain
$D_e(h_0)\ge 2\deg h_0(w^2,w)\ge 2e(\mu-r)$, whence
$D_e(h)=2er+D_e(h_0)\ge 2e\mu$. This proves \eqref{maxwt}.

\emph{Step 3 (Weighted collision into the origin).} Let $J$ be the
jet evaluation map at the $(b+e)$-tuple
$Q=(Q_i,Q'_j)$ with orders $(a_i,\mu^e)$, and let $D$ be an upper
bound on $D_n(f\circ\Phi)$ over nonzero $f\in S_d$. For each
$0\le k\le D$, let $p_k(f)$ be the $(4,n)$-weighted homogeneous
component of $f\circ\Phi$ of weight $k$, set $E_k(f)=J(p_k(f))$,
and let $T_k$ be the image under $J$ of all polynomials in
$\CC[u,v]$ supported on monomials of $(4,n)$-weight at most $k$
(so $T_{-1}=0$ and $\operatorname{im}(E_k)\subseteq T_k$). For every $z\in\CC$, consider the scaled map
$\sigma_z(u,v)=(z^4u,z^nv)$. Evaluating the labeled Taylor matrix
(for orders $(a_i,\mu^e)$) at the tuple $\Phi(\sigma_z(Q))$, the
Zariski-closedness established above gives a nonzero $f\in S_d$ in
its kernel for every $z\in\CC$. Because polynomial pullback
cannot decrease the prescribed orders of vanishing, every such $f$
satisfies
\[
 0=J(f\circ\Phi\circ\sigma_z)
  =\sum_{k=0}^D z^k J\bigl(p_k(f)\bigr)
  =\sum_{k=0}^D z^k E_k(f),
\]
whence $\ker E(z)\ne0$ for every $z\in\CC$. Applying
Lemma~\ref{collision} (with $F=0$) yields a single nonzero
$f\in S_d$ such that $J(p_k(f))\in T_{k-1}$ for every
$0\le k\le D$. Hence for every occupied weight $k$ of $f\circ\Phi$
(i.e.\ $p_k(f)\ne0$), there exists $g_k\in\CC[u,v]$ supported on
monomials of $(4,n)$-weight strictly less than $k$ (with $g_0=0$)
such that $J(p_k(f))=J(g_k)$. Because $p_k(f)$ is nonzero and
weighted homogeneous of weight $k$, the difference $p_k(f)-g_k$ is
nonzero, belongs to $\ker J$, and has maximum weight
$D_n(p_k(f)-g_k)=k$. By \eqref{maxwt}, $k\ge 4A+2e\mu$ for every
occupied weight $k$ of $f\circ\Phi$. Comparing with
\eqref{valuation} (which guarantees an occupied weight
$k<2d\sqrt n$) yields $4A+2e\mu<2d\sqrt n$, proving
\eqref{weightedineq}.
\end{proof}

\begin{corollary}[Strict Nagata \cite{OAI} from valuative Nagata]\label{nagatacor}
For every integer $q\ge10$, every plane curve of degree $d>0$ with
multiplicities $a_1,\ldots,a_q$ at $q$ very general points
satisfies $\sum_{i=1}^q a_i<d\sqrt q$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{weighted} with $b=q$ and $e=0$ (so
$n=4q\ge40>36$). Then \eqref{weightedineq} gives
$2\sum_{i=1}^q a_i<d\sqrt{4q}=2d\sqrt q$.
\end{proof}

\section{A four-point degeneration with residual points}\label{gluing}

Write $B_j$ for the $(j+1)$-dimensional space of binary forms of
degree $j$ in $x,y$. For $M\in\GL_2(\CC)$, let
$M^*\colon B_j\to B_j$, $(M^*p)(X)=p(MX)$ (for $p\in B_j$ and
$X=(x,y)^\top$), denote the induced linear automorphism.

Geometrically, this section implements the four-point degeneration
with $e$ residual points sketched in the Introduction (\'Evain
\cite{Eva}, Buckley--Zompatori \cite[Theorem~2]{BZ}, and
Ciliberto--Miranda \cite{CM98}). Twisting the central fiber by
$-2m\sum_{i=1}^b\PP^2_i$ matches the restrictions along the $b$
exceptional lines $E_i\cong\PP^1$ of the lower system
$((2m)^b,m^e)$ on $X_b$ against the codimension-$m$ trace subspaces
in $H^0(E_i,\mathcal O_{E_i}(2m))\cong B_{2m}$ cut out by four
multiplicity-$m$ points on each $\PP^2_i$. Lemmas~\ref{binary}
and~\ref{submod} establish transversality of these matching
conditions under independent $\GL_2(\CC)$-actions on each $B_{2m}$,
and Proposition~\ref{transfer} carries out the degeneration
algebraically via Lemma~\ref{collision}, whose multi-order
filtration forces all lower-order terms ($k<2m$) to vanish while
imposing the degree-$2m$ trace conditions in a single step.

\begin{lemma}\label{binary}
Let $W\subset B_j$ be a subspace of codimension $a$, and let
$\mathcal F$ be any finite family of subspaces of $B_j$. There
exists $M\in\GL_2(\CC)$ such that for every $A\in\mathcal F$,
\[
 \dim\bigl(A\cap(M^*)^{-1}W\bigr)=\max\{0,\dim A-a\},
\]
equivalently, $A\to B_j/(M^*)^{-1}W$ has maximal rank
$\min\{\dim A,a\}$.
\end{lemma}
\begin{proof}
The assertion is immediate if $W=0$ or $W=B_j$, and we may
discard $A=0$ or $A=B_j$ from the family. For each remaining $A$,
the Transversality Lemma of Ciliberto--Miranda
\cite[Proposition~3.1]{CM98} implies that the locus
\[
 U_A=\bigl\{M\in\GL_2(\CC) :
 \operatorname{rank}\bigl(A\to B_j/(M^*)^{-1}W\bigr)=\min\{\dim A,a\}\bigr\}
\]
is nonempty. Passing to fixed bases, the map
$A\to B_j/(M^*)^{-1}W\cong B_j/W$ is given by composing
$M^*\colon B_j\to B_j$ with the projection $B_j\to B_j/W$, so its
matrix entries are polynomial in the entries of $M$. Hence $U_A$ is
the nonvanishing locus of the $\min\{\dim A,a\}$-minors of this
matrix, and is therefore a nonempty Zariski-open subset of the
irreducible variety $\GL_2(\CC)$. Since $\mathcal F$ is finite, the
intersection $\bigcap_{A\in\mathcal F} U_A$ is nonempty, and any
$M$ in this intersection satisfies the claim.
\end{proof}

The next lemma is essentially the multi-line transversality lemma of
Buckley--Zompatori \cite{BZ01} (applied in \cite{BZ} without
residual points). We give a linear-algebraic proof for an
arbitrary vector space $U$, so the result applies directly with
residual conditions imposed.

\begin{lemma}\label{submod}
Let $U$ be a finite-dimensional $\CC$-vector space with linear
maps $h_i\colon U\to B_j$ ($1\le i\le b$). For $J\subseteq[b]:=\{1,\ldots,b\}$
put $X_J=\bigcap_{i\in J}\ker h_i$ and $k(J)=\dim X_J$
(with $X_\varnothing=U$). Assume $X_{[b]}=0$ and $k(J)$ depends
only on $|J|$. Let $W_1,\ldots,W_b\subset B_j$ have a common
codimension $a$. Then there exist $M_1,\ldots,M_b\in\GL_2(\CC)$
such that
\[
 \dim\Bigl(\bigcap_{i=1}^b h_i^{-1}\bigl((M_i^*)^{-1}W_i\bigr)\Bigr)
 =\max\{0,\dim U-ba\}.
\]
\end{lemma}
\begin{proof}
We first prove without using symmetry that for any subset
$R\subseteq[b]$ there exist $M_i\in\GL_2(\CC)$ ($i\in R$) such that
\begin{equation}\label{submodrec}
 \dim\Bigl(\bigcap_{i\in R}h_i^{-1}\bigl((M_i^*)^{-1}W_i\bigr)\Bigr)
 =\max_{J\subseteq R}\bigl\{k(J)-(|R|-|J|)a\bigr\}.
\end{equation}
Induct on $|R|$, allowing $U$ to vary. The case $R=\varnothing$ is
immediate. Write $R=R'\cup\{i\}$ with $i\notin R'$. By
Lemma~\ref{binary}, choose one $M_i\in\GL_2(\CC)$ so that
$(M_i^*)^{-1}W_i$ is simultaneously transverse to all finitely
many subspaces $A_J=h_i(X_J)\subset B_j$ for $J\subseteq R'$.
Since $\dim A_J=k(J)-k(J\cup\{i\})$, rank--nullity on $X_J$ gives
for $U'=h_i^{-1}((M_i^*)^{-1}W_i)$ and $k'(J)=\dim(X_J\cap U')$
the identity
\[
 k'(J)=k(J)-\min\bigl\{a,\,k(J)-k(J\cup\{i\})\bigr\}
      =\max\bigl\{k(J)-a,\,k(J\cup\{i\})\bigr\}.
\]
Applying the induction hypothesis to $U'$ and $R'$ yields
\eqref{submodrec}, as subsets of $R$ either omit $i$ (from
$k(J)-a$) or contain $i$ (from $k(J\cup\{i\})$).

To evaluate \eqref{submodrec} at $R=[b]$, note that
$X_A\cap X_B=X_{A\cup B}$ and $X_A+X_B\subseteq X_{A\cap B}$, so
\[
 k(A)+k(B)\le k(A\cap B)+k(A\cup B)
\]
for all $A,B\subseteq[b]$. Hence $f(J)=k(J)+|J|a$ is symmetric and
supermodular. Let $J\subseteq[b]$ maximize $f$ with $|J|$ as large
as possible. If $0<|J|<b$, replacing one element of $J$ by an
element outside $J$ gives another maximizer $J'$ with
$|J\cup J'|=|J|+1$. Supermodularity now gives
\[
 2f(J)=f(J)+f(J')\le f(J\cap J')+f(J\cup J')\le f(J)+f(J\cup J'),
\]
so $J\cup J'$ is a larger maximizer, a contradiction. Thus $f$
attains its maximum at $J=\varnothing$ (value $\dim U$) or
$J=[b]$ (value $k([b])+ba=ba$). Subtracting $ba$ in
\eqref{submodrec} finishes the proof.
\end{proof}

\begin{proposition}\label{transfer}
Fix $b\ge1$, $e\ge0$ and $m>0$. Suppose the two jet maps in
degree $d$ at $b+e$ very general points satisfy
\begin{equation}\label{outer}
 \begin{array}{rll}
     ((2m)^b,m^e)&\colon&\text{surjective},\\
     ((2m+1)^b,m^e)&\colon&\text{injective}.
 \end{array}
\end{equation}
Then \eqref{target} holds in degree $d$ for $n=4b+e$.
\end{proposition}
\begin{proof}
\emph{Step 1 (Four-point system on a single exceptional plane
$\PP^2_i$).} Modeling four general points on $\PP^2_i$ by the unit
square $Z=\{0,1\}^2$ (the base locus of the conic pencil spanned by
$A$ and $B$ below), we evaluate order-$m$ jets on $S_{2m}$ at $Z$. For each vertex $u=(u_1,u_2)\in Z$,
put
\[
 A=x(x-1),\qquad B=y(y-1),\qquad c_u=\bigl(x-(1-u_1)\bigr)\bigl(y-(1-u_2)\bigr).
\]
Then $c_u(u)=(2u_1-1)(2u_2-1)\ne0$ while $c_u$ vanishes at the
other three vertices. The $4\len(m)$ polynomials $c_u A^r B^s$
($u\in Z$, $r+s<m$) lie in $S_{2m}$. At any vertex $v\ne u$ of $Z$, each of $c_u,A,B$
vanishes, so $c_u A^r B^s$ vanishes to order at least $r+s+1$.
At $u$, its lowest homogeneous Taylor term in the local
coordinates $X_1=x-u_1$, $X_2=y-u_2$ is
$c_u(u)(2u_1-1)^r(2u_2-1)^s X_1^r X_2^s\ne0$. Thus among all jet
rows of total order at most $r+s$, the column $c_u A^r B^s$ has a
single nonzero entry, in the row for vertex $u$ and monomial
$X_1^r X_2^s$. Ordering rows and columns by total jet order gives
a triangular matrix with nonzero diagonal, so order-$m$ jet
evaluation at $Z$ is surjective on $S_{2m}$.

Its kernel therefore
has dimension $N_{2m}-4\len(m)=m+1$. The $m+1$ polynomials
$A^r B^{m-r}$ ($0\le r\le m$) lie in this kernel and have linearly
independent top homogeneous parts $x^{2r}y^{2m-2r}\in B_{2m}$.
Hence taking degree-$2m$ top parts is injective on the kernel, no
nonzero polynomial in $S_{2m-1}$ vanishes to order $m$ at all four
vertices of $Z$, and the space $W\subset B_{2m}$ of top parts of
solutions in $S_{2m}$ is
\[
 W=\operatorname{span}\{x^{2r}y^{2m-2r} : 0\le r\le m\},
 \qquad \operatorname{codim}_{B_{2m}} W=m.
\]
For any $M\in\GL_2(\CC)$, a polynomial $p$ vanishes to order $m$
at $MZ$ if and only if $M^*p$ does at $Z$, so $MZ$ still has
injective order-$m$ jets below degree $2m$, surjective jets in
degree $2m$, and degree-$2m$ top-part space $(M^*)^{-1}W$.

\emph{Step 2 (Transverse matching along the $b$ seam lines).} Take
a very general tuple consisting of $b$ centres $P_i$ and $e$
residual points $R_l$. Let $U\subset S_d$ be the kernel of the
lower jet map in \eqref{outer}, so
$\dim U=N_d-b\len(2m)-e\len(m)$, and, writing $[g(X)]_k\in B_k$ for the degree-$k$ homogeneous
part of a polynomial $g(X)$ in $X=(x,y)$, let
$h_i\colon U\to B_{2m}$ be $h_i(f)=[f(P_i+X)]_{2m}$. For each $J\subseteq[b]$,
$X_J=\bigcap_{i\in J}\ker h_i$ is the system in $S_d$ with order
$2m+1$ at the centres in $J$, order $2m$ at $[b]\setminus J$, and
order $m$ at the $e$ residual points. By the second line of
\eqref{outer}, $X_{[b]}=0$. At a very general $(b+e)$-tuple, the
generic dimensions $k(J)=\dim X_J$ depend only on $|J|$ by
permutation symmetry of the first $b$ points. By
Lemma~\ref{submod} with $W_i=W$ and $a=m$, there exist
$M_1,\ldots,M_b\in\GL_2(\CC)$ such that the subspace
\[
 U_0=\bigcap_{i=1}^b h_i^{-1}\bigl((M_i^*)^{-1}W\bigr)\subset U
\]
has dimension $\max\{0,\dim U-bm\}=\max\{0,N_d-(4b+e)\len(m)\}$,
since $\len(2m)+m=4\len(m)$.

\emph{Step 3 (Degeneration and semicontinuity).} Collide four
points at each centre $P_i$ along the vectors $Z_i=M_i Z$, placing
the $4b+e$ points at $P_i+zM_i u$ ($u\in Z$) and $R_l$
($1\le l\le e$). Let $F$ be order-$m$ jet evaluation at
the $e$ fixed points $R_l$, let $L_i$ evaluate order-$m$ jets at
$M_i Z$ (into target $Y_i$), and put (with $T_{-1}=0$)
\[
 T=\bigoplus_{i=1}^b Y_i,\qquad
 E_k(f)=\Bigl(L_i\bigl([f(P_i+X)]_k\bigr)\Bigr)_{i=1}^b,\qquad
 T_k=\bigoplus_{i=1}^b L_i(S_k)
 \qquad(0\le k\le d).
\]
For $z\ne0$, the affine map $X\mapsto P_i+zX$ is invertible, so
vanishing of $f\in S_d$ to order $m$ at $P_i+zM_i u$ ($u\in Z$)
is equivalent to $L_i(f(P_i+zX))=0$, i.e.\
$E(z)(f)=\sum_{k=0}^d z^k E_k(f)=0$. If $f\in\ker F$ satisfies
$E_k(f)\in T_{k-1}$ for every $0\le k\le d$, then for each centre
$P_i$ and each $k$ there exists $g_{i,k}\in S_{k-1}$ (with
$S_{-1}=0$) such that $q_{i,k}:=[f(P_i+X)]_k-g_{i,k}\in S_k$
vanishes to order $m$ at $M_i Z$ and has degree-$k$ top part
$[f(P_i+X)]_k$. By our square calculation, this forces
$[f(P_i+X)]_k=0$ for all $k<\min\{2m,d+1\}$ (so if $d<2m$ then
already $f=0\in U_0$, while if $d\ge2m$ then $f\in U$) and, when
$d\ge2m$, $h_i(f)=[f(P_i+X)]_{2m}\in(M_i^*)^{-1}W$ (hence
$f\in U_0$). Because $P_i,R_l$ are distinct and each $M_i Z$ has
four distinct elements, Lemma~\ref{collision} gives a nonzero
$z\in\CC$ for which all $4b+e$ points are pairwise distinct and
have jet kernel dimension at most $\dim U_0=\max\{0,N_d-n\len(m)\}$. Since the kernel dimension is
always at least $\max\{0,N_d-n\len(m)\}$ and attains its minimum
at very general tuples, \eqref{target} holds in degree $d$.
\end{proof}

\section{The two outer jet maps and baseline coverage}\label{outerproof}

Write $n=4b+e$ with $e\in\{0,2,3,5\}$ according to $n\bmod 4$
(using $e=5$ when $n\equiv1\pmod4$), and put
\[
 x=\sqrt n,\qquad q=b+e,\qquad y=\sqrt q,\qquad
 \Lambda=nm(m+1).
\]
In this section $n\ge36$ and $m>x/2$ (i.e.\ $n<4m^2$). Note that
$b\ge8$, $q\ge9$, $4y^2=x^2+3e$, and $q=9$ occurs only when
$n=36$ and $e=0$. At either critical degree $d\in\{d_-,d_+\}$ from
\eqref{critdef}, the definition $N_{d_-}\le n\len(m)<N_{d_-+1}$
yields
\begin{equation}\label{window}
 d(d+1)\le \Lambda<(d+2)(d+3).
\end{equation}

For the lower bound on $d+3$, let $u\in\RR$ satisfy
$0\le u\le x/2$ and $x\le(8m+2)u$. Completing the square gives
\begin{align*}
 (mx+x/2-u)^2 &= \Lambda+\frac{x(x-(8m+2)u)}{4}-u(x/2-u) \\
             &\le \Lambda < (d+2)(d+3) < (d+5/2)^2,
\end{align*}
and taking positive square roots yields
\begin{equation}\label{critlower}
 d+3 > mx+\frac{x}{2}+\Bigl(\frac{1}{2}-u\Bigr).
\end{equation}
Similarly, $d(d+1)\le \Lambda$ and $n>1$ immediately yield
\begin{equation}\label{critupper}
 d+\frac{1}{2} < x\Bigl(m+\frac{1}{2}\Bigr).
\end{equation}

\begin{proposition}\label{residual}
Let $n=4b+e\ge36$ with $e\in\{0,2,3,5\}$, let $m>x/2$, and let
$d\in\{d_-,d_+\}$.
\begin{enumerate}
\item The upper jet map $((2m+1)^b,m^e)$ in \eqref{outer} is
injective in degree $d$.
\item If $mx+y<d+3$, or if $e>0$ and $mx+y\le d+3$, then the
lower jet map $((2m)^b,m^e)$ in \eqref{outer} is surjective in
degree $d$, and hence \eqref{target} holds in degree $d$.
\item The inequality $mx+y<d_++3$ always holds at the upper
critical degree $d_+$. Hence \eqref{target} holds at $d_+$ for
every $n\ge36$ and $m>x/2$.
\item If $x\ge3e$, then $mx+y<d_-+3$ holds as well, so
\eqref{target} holds in every degree.
\end{enumerate}
\end{proposition}
\begin{proof}
On the blow-up $\pi\colon X_q\to\PP^2$ at $q$ very general points,
let
\[
 D=dH-2m\sum_{i=1}^b E_i-m\sum_{j=b+1}^{b+e}E_j,
 \qquad
 D'=dH-(2m+1)\sum_{i=1}^b E_i-m\sum_{j=b+1}^{b+e}E_j
\]
be the divisors of the lower and upper systems in \eqref{outer} in
degree $d$, and write $w=(2^b,1^e)$ and $\mathbf1=(1^q)$. For any
multiplicity vector $v=(v_1,\ldots,v_q)$, let
$\mathcal I_v=\bigcap_{i=1}^q\mathcal I_{p_i}^{v_i}$. Since
$D\cdot E_i\ge0$, we have
$\pi_*\mathcal O_{X_q}(D)=\mathcal I_{((2m)^b,m^e)}(d)$ and
$R^1\pi_*\mathcal O_{X_q}(D)=0$, so
$H^i(X_q,\mathcal O(D))\cong H^i(\PP^2,\mathcal I_{((2m)^b,m^e)}(d))$
for $i=0,1$ (and likewise
$H^0(X_q,\mathcal O(D'))\cong H^0(\PP^2,\mathcal I_{((2m+1)^b,m^e)}(d))$).

For~(1), Proposition~\ref{weighted} shows that $F(w)$ is nef on $X_q$. Using
$4b+e=n=x^2$ and \eqref{critupper}, we compute
\begin{equation}\label{high}
 D'\cdot F(w)=xd-nm-2b < \frac{n-x}{2}-2b=\frac{e-x}{2}<0,
\end{equation}
since $e\le5<6\le x$. Thus $H^0(X_q,\mathcal O(D'))=0$, proving~(1).

For~(2), set $\varepsilon=d+3-mx-y\ge0$. Recalling that
$F(w)=xH-2\sum_{i=1}^b E_i-\sum_{j=b+1}^{b+e}E_j$,
$F(\mathbf1)=yH-\sum_{i=1}^q E_i$, and
$K_{X_q}=-3H+\sum_{i=1}^q E_i$, we decompose the integral divisor
$D-K_{X_q}$ as
\[
 D-K_{X_q}=mF(w)+F(\mathbf1)+\varepsilon H.
\]
For $q\ge10$, Corollary~\ref{nagatacor} gives nefness of
$F(\mathbf1)$. For $q=9$ this follows from
$F(\mathbf1)=F(2^9)/2$ and Proposition~\ref{weighted}. Thus
$N_0=mF(w)+F(\mathbf1)$ and $D-K_{X_q}=N_0+\varepsilon H$ are nef
$\RR$-divisors. Moreover, $F(w)^2=F(\mathbf1)^2=0$, $N_0\cdot H\ge0$,
and
\[
 (xy)^2=nq=(4b+e)(b+e)=(2b+e)^2+be,
\]
so $F(w)\cdot F(\mathbf1)=xy-(2b+e)$ is nonnegative in all cases
and strictly positive whenever $e>0$ (since $b\ge8$). Hence
\[
 (D-K_{X_q})^2\ge 2m\bigl(xy-(2b+e)\bigr)+\varepsilon^2>0
\]
whenever $\varepsilon>0$, or $e>0$ and $\varepsilon\ge0$. Moreover,
$(D-K_{X_q})\cdot C>0$ for every irreducible curve $C\subset X_q$.
Indeed, each $E_i$ meets $D-K_{X_q}$ in $2m+1$ or $m+1$, while any strict
transform of a plane curve meets $F(w)$ strictly positively for
$q\ge10$ (Proposition~\ref{weighted}) and meets $\varepsilon H$
strictly positively when $q=9$ (where $e=0$ forces
$\varepsilon>0$). By the Nakai--Moishezon criterion, the integral
divisor $D-K_{X_q}$ is ample. Kodaira vanishing gives
$H^1(X_q,\mathcal O(D))=0$, hence
$H^1(\PP^2,\mathcal I_{((2m)^b,m^e)}(d))=0$, i.e.\
surjectivity of the lower jet map. Proposition~\ref{transfer} now
yields \eqref{target} in degree $d$.

For~(3), applying \eqref{critlower} at $d=d_-$ with $u=1/4$
(valid since $2m+1/2>x$) gives
$d_-+3>mx+x/2+1/4$, hence $d_++3>mx+x/2+5/4$. Since $x\ge6$ and
$e\le5$, we have $4y^2=x^2+3e\le x^2+15<(x+2)^2$, so $y<x/2+1$ and
$mx+y<d_++3$. Finally, for~(4), $x\ge3e$ gives
$4y^2=x^2+3e\le x^2+x<(x+1/2)^2$, so $y<x/2+1/4<d_-+3-mx$.
\end{proof}

\begin{corollary}\label{baseline}
Equation~\eqref{target} holds for all $d,m\ge0$ if $n\ge225$,
and also if $n\ge36$ and $n$ is even, or $n\ge81$ and
$n\equiv3\bmod4$.
\end{corollary}
\begin{proof}
The case $m=0$ is immediate. For $0<m\le x/2$ (i.e.\ $n\ge4m^2$)
this is Ro\'e's theorem \cite{Roe}. For $m>x/2$,
every listed case satisfies $x\ge3e$, so
Proposition~\ref{residual}(4) applies.
\end{proof}

\section{Xu's inequality and all \texorpdfstring{$n\ge36$}{n >= 36}}\label{sharp}

It remains to verify \eqref{target} at the lower critical degree
$d=d_-$ when $n<4m^2$ and $x<3e$ (in particular $e\in\{3,5\}$
and $36\le n<225$). Since $m\le42$ will follow from Dumnicki's theorem \cite{Dum}
together with strict Nagata (see the proof of Theorem~\ref{main}
below), we assume $m\ge43$ throughout this section. We first record Xu's moving-point inequality \cite{Xu}
in the form needed for the five remaining counts with $e=5$.

\begin{lemma}[Xu's moving-point inequality]\label{xu}
Let $C\subset\PP^2$ be an irreducible curve of degree $\ell>0$
with actual multiplicities $a_1,\ldots,a_b$ and $c_1,\ldots,c_e$
at $q=b+e$ very general points. Put
\[
 Q_a=\sum_{i=1}^b a_i^2,\qquad Q_c=\sum_{j=1}^e c_j^2,\qquad
 A=\sum_{i=1}^b a_i,\qquad B=\sum_{j=1}^e c_j,\qquad
 \eta=Q_a+Q_c-\ell^2.
\]
\begin{enumerate}
\item For every positive multiplicity $t$ among the $a_i,c_j$,
one has $\eta\le t$.
\item If $b\ge1$, $e=5$, and $B\ge1$, then
\begin{equation}\label{xup}
 P:=\frac{A^2}{b}+\frac{B^2}{5}-\ell^2 \ \le\ \frac{B}{5}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1) we give the moving-point argument \cite{Xu} in the
coordinates of Remark~\ref{rem:verygeneral}. Let $f(x,y)$ be an
affine equation of $C$ and $P$ a marked point of multiplicity
$t>0$. Choose a coordinate direction in which the degree-$t$
initial form at $P$ has nonzero derivative. Differentiate with
respect to that coordinate of $P$, fixing all other marked
coordinates. This defines a derivation on the rational function
field they generate over $\QQ$, which extends to $\CC$ by
completing a transcendence basis and using characteristic zero.

Apply the derivation to the coefficients of $f$, keeping $x,y$
fixed. In the Taylor expansion at $P$, the term of degree $t-1$
in the resulting polynomial $g$ is the negative of the chosen
derivative of the initial form. Thus $g$ has order exactly $t-1$
at $P$ and at least the original orders at every other marked
point. Since $\deg g\le\ell$ and $f$ is irreducible and does not
divide $g$, B\'ezout gives $\ell^2\ge Q_a+Q_c-t$.

For~(2), Cauchy--Schwarz gives $P\le\eta$. Multiplying
$\eta\le c_j$ by $c_j$ and summing over $j=1,\ldots,5$ (noting that
terms with $c_j=0$ contribute~$0$) gives $B\eta\le Q_c$, so
$(B-1)\eta\le Q_c-\eta=\ell^2-Q_a$. Because $B\ge1$ and
$Q_a\ge A^2/b$,
\[
 (B-1)P\le(B-1)\eta\le\ell^2-\frac{A^2}{b}=\frac{B^2}{5}-P.
\]
Adding $P$ and dividing by $B>0$ yields \eqref{xup}.
\end{proof}

Suppose now $m\ge43$ and $x<3e\le15$ (so $8m+2\ge346$). Applying
\eqref{critlower} with $u=1/20$ when $8\le x<15$ gives
$d_-+3>mx+x/2+9/20$, where $4(x/2+9/20)^2>x^2+15\ge4y^2$. When
$6\le x<8$, taking $u=1/40$ gives $d_-+3>mx+x/2+19/40$, where
$4(x/2+19/40)^2>x^2+3e=4y^2$ whenever $e\le3$ or ($e=5$ and
$n\ge57$, i.e.\ $x\ge15/2$). In all these cases $mx+y<d_-+3$, so
Proposition~\ref{residual}(2) applies directly. There remain only
the five counts
\begin{equation}\label{fiven}
 n=4b+5\in\{37,41,45,49,53\},\qquad 8\le b\le12,\qquad e=5.
\end{equation}

\begin{lemma}\label{finite}
For \eqref{fiven} and $m\ge43$, the lower adjoint divisor
\[
 M=(d_-+3)H-(2m+1)\sum_{i=1}^b E_i-(m+1)\sum_{j=b+1}^{b+5}E_j
\]
is ample on $X_q$.
\end{lemma}
\begin{proof}
Put $k=d_-+3$, $\alpha=2m+1\ge87$, $\beta=m+1$, and $c=k-mx$.
By \eqref{critlower} with $u=1/40$ we have $c>x/2+19/40$.
Expanding $(mx+c)^2-b\alpha^2-5\beta^2$ using $4b+5=n=x^2$ and
$b+5=q\le17$ gives
\begin{align*}
 M^2&=2m(xc-2b-5)+c^2-q \\
    &>2m\Bigl(\frac{19x}{40}-\frac{5}{2}\Bigr)-17
     >2\cdot43\cdot\frac{7}{20}-17>0
\end{align*}
since $x\ge6$. The exceptional curves meet $M$ positively.

Let $\widetilde C\subset X_q$ be the strict transform of an
irreducible plane curve $C\subset\PP^2$ of degree $\ell>0$ with
multiplicity sums $A,B$ in the two groups, and suppose
$M\cdot\widetilde C\le0$. Set $s=2A+B$ and $\sigma=x\ell-s$. By
Proposition~\ref{weighted} ($n\ge37>36$), $\sigma>0$. Substituting
$2A=x\ell-\sigma-B$ into $M\cdot\widetilde C\le0$ gives
\[
 0\ge(mx+c)\ell-\alpha A-\beta B
  =\Bigl(m+\frac{1}{2}\Bigr)\sigma+\Bigl(c-\frac{x}{2}\Bigr)\ell-\frac{B}{2},
\]
and hence, using $2m+1\ge87$ and $2(c-x/2)>19/20$,
\begin{equation}\label{obB}
 B=\frac{19\ell}{20}+87\sigma+t,\qquad t>0.
\end{equation}
In particular $B\ge1$, so Lemma~\ref{xu}(2) gives $P\le B/5$.
Completing squares around the volume ray yields the identity
\[
 P=\frac{(A-2b\ell/x)^2}{b}+\frac{(B-5\ell/x)^2}{5}
   -\frac{2\ell\sigma}{x}.
\]
Because $x\ge\sqrt{37}>200/33$, we have
$19/20-5/x>1/8$ (hence $B-5\ell/x>\ell/8+87\sigma+t$) and
$2\ell\sigma/x<\ell\sigma/3$. Comparing the lower bound on $P$ with $B/5$ and multiplying by $5$
gives
\begin{align*}
 0 &\ge \frac{\ell^2}{64}-\frac{19\ell}{20}
       +\Bigl(\frac{87}{4}-\frac{5}{3}\Bigr)\ell\sigma-87\sigma \\
   &\quad +\Bigl(\frac{\ell}{4}-1\Bigr)t
       +87^2\sigma^2+174\sigma t+t^2.
\end{align*}
For $\ell\ge61$ the first two terms combine to
$\ell(\ell/64-19/20)>0$, and the coefficients of $\sigma$
and $t$ are positive. For $\sigma\ge1$, the terms
$87^2\sigma^2-87\sigma$ exceed $15$, while
$\ell^2/64-19\ell/20>-15$ and
$(174\sigma+\ell/4-1)t>0$.
In either case the right-hand side is strictly positive, a
contradiction. Hence $1\le\ell\le60$ and $0<\sigma<1$, which
excludes $n=49$ (where $\sigma=7\ell-s$ is an integer) and forces
$s=S:=\lfloor\sqrt{n\ell^2-1}\rfloor$ (the largest integer strictly
below $x\ell$ for every $n$ in \eqref{fiven}).

From \eqref{obB} we have
$20B>1740x\ell+19\ell-1740S\ge\lfloor\sqrt{1740^2n\ell^2}\rfloor+19\ell-1740S$,
and hence $B\ge u$ where
\[
 u=1+\Bigl\lfloor
 \frac{\lfloor\sqrt{1740^2n\ell^2}\rfloor+19\ell-1740S}{20}\Bigr\rfloor.
\]
Substituting $2A=S-B$ gives the quadratic
\[
 20b\Bigl(P-\frac{B}{5}\Bigr)=F(B):=nB^2-(10S+4b)B+5S^2-20b\ell^2.
\]
For every one of the $5\cdot60=300$ pairs $(b,\ell)$ with
$8\le b\le12$ and $1\le\ell\le60$, exact integer arithmetic
(verified by the script below) checks both
\[
 5S+2b\le nu \qquad\text{and}\qquad F(u)>0.
\]
The minima of $nu-5S-2b$ and $F(u)$ are $109$ and $137$,
respectively, both attained at $(b,\ell)=(9,5)$.
Since $F$ is a convex quadratic in $B$ with axis of symmetry
$(5S+2b)/n\le u\le B$, we have $F(B)\ge F(u)>0$, contradicting
\eqref{xup}. By the Nakai--Moishezon criterion, $M$ is ample.
\end{proof}

\medskip
\noindent\begin{minipage}{\linewidth}
The following Python code verifies both inequalities in
Lemma~\ref{finite} for all $300$ pairs using only integer
arithmetic. Here \texttt{isqrt} denotes the floor of the square root.
\begingroup\small
\begin{verbatim}
from math import isqrt
for b in range(8, 13):
    n = 4*b + 5
    for l in range(1, 61):
        S = isqrt(n*l*l - 1)
        u = (isqrt(1740**2*n*l*l) + 19*l - 1740*S)//20 + 1
        assert 5*S + 2*b <= n*u
        assert n*u*u + 5*S*S > (10*S + 4*b)*u + 20*b*l*l
\end{verbatim}
\endgroup
\end{minipage}
\medskip

\begin{proof}[Proof of Theorem~\ref{main}]
For $m=0$ the claim is immediate, and for $0<m\le x/2$ (i.e.\
$n\ge4m^2$) it is Ro\'e's theorem \cite{Roe}. For
$1\le m\le42$, if $h^0(\PP^2,\mathcal I_{n,m}(d))=0$ then
$N_d-n\len(m)=h^0-h^1\le0$ gives \eqref{target}.
Otherwise Corollary~\ref{nagatacor} yields $d>m\sqrt n$ and
excludes any $(-1)$-curve meeting $D=dH-m\sum_{i=1}^n E_i$
negatively. Indeed, $\sum a_i<\delta\sqrt n$ for any plane
$(-1)$-curve of degree $\delta>0$, and $D\cdot E_i=m$.
Dumnicki's theorem \cite[Theorem~32]{Dum} now gives \eqref{target}.

Assume $m\ge43$ and $m>x/2$. By Proposition~\ref{residual}(1)
and~(3), the upper jet map in \eqref{outer} is injective at both
$d_-,d_+$, and \eqref{target} holds at the upper critical degree
$d_+$. It suffices to prove injectivity at $d_-$.

If $x\ge3e$, Proposition~\ref{residual}(4) settles $d_-$. If
$x<3e$, the two estimates after Lemma~\ref{xu} settle all cases
via Proposition~\ref{residual}(2) except the five counts
\eqref{fiven}. For \eqref{fiven}, Lemma~\ref{finite} shows that
$D-K_{X_q}$ is ample at $d_-$, so Kodaira vanishing and
Proposition~\ref{transfer} yield \eqref{target} at
$d_-$, completing the proof.
\end{proof}

\begin{remark}[Fewer than $36$ points]\label{rem:threshold}
The bound $n\ge36$ reflects the range of our uniform argument for
weighted nefness in Proposition~\ref{weighted}. The four-point
transfer in Proposition~\ref{transfer} allows us to vary the number
of clusters even for fixed $n$. For smaller $n$, a natural approach
is to choose the grouping case by case and use the geometry of the
resulting blow-up to study the two outer systems at the critical degrees.
\end{remark}

\section{Lean 4 formalization and comparison of the proofs}\label{leansec}

The project
\href{https://github.com/hanz-g/Homogeneous-SHGH36/tree/v1.1.0}{\texttt{SHGH36} (tag \texttt{v1.1.0})}
proves Theorem~\ref{main} in Lean~4.37.0-rc2 \cite{Lean4} using
\href{https://github.com/leanprover-community/mathlib4/tree/a7bad5ae42e320dcf36ebf887120108d5239c727}{\texttt{mathlib}}
\cite{mathlib} and
\href{https://github.com/TauCetiProject/TauCeti/tree/36c3a6a1a733119b5df3dc6028e26d69ecca6a8c}{\texttt{TauCeti}} (an auxiliary Lean~4 library).
This section compares the formalization with the proof in this
paper. Where the project's Lean libraries lacked a cited result
in the required form, we explain how the formalization obtains
the necessary conclusions. We also describe how it recasts parts
of the geometric argument in terms of polynomials and jets.

In \href{https://github.com/hanz-g/Homogeneous-SHGH36/blob/v1.1.0/SHGH36/Explicit.lean}{\texttt{SHGH36/Explicit.lean}},
the statement of \texttt{SHGH36.\allowbreak homogeneous\_SHGH\_explicit}
uses only Lean and \texttt{mathlib} primitives. For every $n\ge36$
there is a countable family of nonzero rational polynomials,
homogeneous separately in each of $n$ triples of variables. The
complement of the union of their zero loci in $(\PP^2_\CC)^n$
is nonempty. Every tuple in it consists of distinct points satisfying
\[
 \dim_\CC\Bigl(\bigcap_{i=1}^n I(P_i)^m\Bigr)_d
 =\max\Bigl\{0,\binom{d+2}{2}-n\binom{m+1}{2}\Bigr\}
 \qquad(\forall\,d,m\ge0),
\]
where $I(P_i)$ is the homogeneous ideal of $P_i$. The same
exceptional union works for all $d,m$. The theorem
\texttt{SHGH36.\allowbreak homogeneous\_SHGH\_global} in
\href{https://github.com/hanz-g/Homogeneous-SHGH36/blob/v1.1.0/SHGH36.lean}{\texttt{SHGH36.lean}}
expresses the result in terms of global sections on the standard
affine cover. The companion theorem
\texttt{SHGH36.\allowbreak nagata\_explicit} gives the strict
Nagata inequality for $n\ge10$ points of $\CC^2$ whose $2n$
coordinates are algebraically independent over $\QQ$. It applies
to nonzero polynomials of positive total degree and allows unequal
prescribed orders.

The \href{https://github.com/hanz-g/Homogeneous-SHGH36/blob/v1.1.0/tests/AllAxioms.lean}{axiom audit}
of $114$ modules found only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. The
\href{https://github.com/hanz-g/Homogeneous-SHGH36/blob/v1.1.0/tests/Replay.lean}{kernel replay}
checked $2{,}024$ distinct project declarations against the imported
libraries. The
\href{https://github.com/hanz-g/Homogeneous-SHGH36/blob/v1.1.0/README.md}{README}
gives the commands for both checks.

A separate export of ten entry points and their dependencies was
accepted by \texttt{leanchecker}, \texttt{leanchecker-paranoid}
and \texttt{nanoda}. The export contains $38{,}172$ declarations including
imports, as recorded in the \texttt{v1.1.0} proof guide, \S13.4.

\subsection{Differences from the proof in this paper}\label{leandiff}

Both proofs use the filtered rank estimate of Lemma~\ref{collision}
and the four-point transfer of Proposition~\ref{transfer}.

\begin{enumerate}
\item \emph{Valuative Nagata via formal Tate theta series.}
Working over $\operatorname{Frac}(\CC[[t]])$, the formalization
constructs formal Fourier theta series, derives a Hesse cubic
relation with unit normal derivative, and proves full column rank
on Tevelev's half-open triangle by falling-factorial Vandermonde
interpolation. After truncating a normal displacement, the proof
transfers a nonzero minor to $\CC$ using $\QQ$-algebraically
independent coefficients. Applying the degree-$3d$ chart with
cutoff $\lceil6d\sqrt n\rceil$ to $f^3$ gives \eqref{valuation}
for every nonzero $f\in S_d$.

\item \emph{Nine-point nefness and $\GL_2$-transversality.}
For the bound $\sum_{i=1}^9 a_i\le3d$, the proof specializes
the points to $(i^3,i)$ for $i=0,\ldots,8$. If $f(t^3,t)$ is
nonzero, its degree is at most $3d$. Otherwise one removes the
factor $x-y^3$ and argues by induction on $d$.
For Lemma~\ref{binary}, Hasse derivatives on $B_j$ give
Wronskians whose nonvanishing follows by reduction to a
Vandermonde determinant. With a pivot $v$ chosen for $W$, the
proof varies $u$ and $t\ne0$ in the matrices
$M_v(u,t)=\bigl(\begin{smallmatrix}u&t-uv\\1&-v\end{smallmatrix}\bigr)$
to obtain simultaneous transversality.

\item \emph{Elementary adjoint interpolation in place of
Kodaira vanishing.}
For distinct points $P_i$ over an infinite field $K$, put
$k=d+3$ and $u_i=w_i+1$. Jet evaluation at orders $w_i$ is
surjective on $S_d\subset K[x,y]$ provided
\[
 \sum_i u_i^2<k^2,\qquad
 \sum_i u_i\operatorname{ord}_{P_i}(F)\le k\deg F
 \quad\text{for every irreducible }F\in K[x,y].
\]
Failure of surjectivity would give a nonzero functional $L$ on
$K[x,y]$ vanishing on $S_d$ and on $\bigcap_i\mathfrak m_i^{w_i}$.
Let $R$ be the rank of $(g,h)\mapsto L(gh)$ and let $f$ have
minimal degree $t$ among nonzero polynomials in its radical. With
\[
 a_i=\min\bigl\{\operatorname{ord}_{P_i}(f),\lfloor u_i/2\rfloor\bigr\},
 \qquad S=\sum_i u_i a_i,
\]
orthogonality of jet kernels gives
$0<R\le\sum_i a_i(u_i-a_i)<k^2/4$. The degree bound for this
pairing gives $2t\le k$. Factoring $f$ yields $S\le kt$, and
$S=0$ would force $R=0$. Thus Cauchy--Schwarz gives
$\sum_i a_i^2>S^2/k^2$, so
\[
 R<(S/k)(k-S/k)\le t(k-t).
\]
On the other hand, the plane complete-intersection argument shows
that every polynomial in the radical of degree at most $d+1-t$
is divisible by $f$. This gives $R\ge t(k-t)$, a contradiction.

\item \emph{Nine-cluster strong induction and exponent diagrams
for $4m^2\le n$.}
After handling $m=0,1$ directly, the proof uses strong induction
on $n$. For $n\ge324$, it forms nine clusters of sizes
$\lfloor n/9\rfloor$ or $\lfloor n/9\rfloor+1$ and removes cubic
factors at the nine outer centres. For $81\le n<324$, it uses
nine clusters with the inner systems checked by exponent diagrams.
For $36\le n<81$, it checks diagrams directly. Together the two
finite ranges use $115$ distinct pairs $(m,d+1)$, certified by
monomial-diagram cuts justified using Euler operators.

\item \emph{Bounded orders and Xu's inequality.}
The lower-degree computation concerns triples $(b,e,m)$ with
\[
 e\in\{2,3,5\},\quad 36\le n=4b+e<225,\quad
 n<4m^2,\quad 1\le m\le42.
\]
Of the $5{,}205$ triples, $5{,}190$ satisfy the test in
Proposition~\ref{residual}(2), including $39$ cases of equality.
For another five triples the jet kernel at $d_+$ has dimension
one. A nonzero $f$ in the kernel at $d_-$ would give three
independent elements $f,xf,yf$ in the kernel at $d_+$.
The last ten triples all have $e=5$. Xu's inequality excludes
the potential obstructions by a tail bound for $\ell\ge160$
and quadratic vertex tests for $1\le\ell\le159$.
The proof of the inequality uses first-order jet deformation at
one point and affine B\'ezout.

\item \emph{Certificates and genericity.}
Lean checks the finite certificates in the kernel using
\texttt{decide +kernel}. The numerical tests use
\texttt{Nat.sqrt} for integer square roots. The formalization
uses $\QQ$-algebraically independent affine coordinates, as in
Remark~\ref{rem:verygeneral}.
\end{enumerate}

The main differences are summarized in Table~\ref{leantable}.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{7cm}@{}}
\hline
\textbf{Component} & \textbf{This paper} & \textbf{Lean formalization} (\texttt{SHGH36} \texttt{v1.1.0}) \\\hline
Valuative input &
  Tevelev \cite[Theorem~C]{Tev} and truncation &
  Formal Tate theta series and a half-open triangle \\
$9$-point nefness \& transversality &
  Smooth cubic and transversality \cite{CM98} &
  Cubic graph $x=y^3$ and Hasse--Wronskian determinants \\
Lower jet map &
  Kodaira vanishing (\S\S\ref{outerproof}--\ref{sharp}) &
  Elementary adjoint pairing in $K[x,y]$ \\
Range $4m^2\le n$ &
  Ro\'e \cite{Roe} &
  Nine-cluster induction and $115$ diagram certificates \\
Bounded orders $m\le42$ &
  Dumnicki \cite{Dum} and Cor.~\ref{nagatacor} &
  $5{,}205$ triples, including $10$ requiring Xu's bound \\
Xu and finite checks &
  Moving-point argument \cite{Xu} and $300$ integer checks &
  Jet deformation and kernel-checked inequalities \\
\hline
\end{tabular}
\medskip
\caption{Proof of Theorem~\ref{main} in the paper and in Lean.}
\label{leantable}
\end{table}

\FloatBarrier
\clearpage

\section*{Statement on the use of AI}

This paper arose as a byproduct of a larger research project in which
artificial intelligence systems were used extensively. In particular,
the entire Lean~4 formalization (\texttt{SHGH36}) and a substantial
portion of the mathematical proofs were produced by AI systems, which
also assisted with computational verification, drafting, and editing.

The human author was primarily responsible for providing mathematical
intuition and the initial framework, setting the overall research
direction and proof strategy, ruling out unviable approaches, and
reading, verifying, and revising the entire manuscript
(with the main theorem independently machine-checked in Lean~4). The
human author takes full responsibility for the accuracy, integrity,
and final content of the paper.

\end{document}